\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\E}{\operatorname{E}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dlog}{\operatorname{dlog}}
\newcommand{\dd}{\partial}
\newcommand{\Om}{\Omega}

\title[Nonscalar matrices that are not commutators]{Matrices in elementary groups that are nonscalar\\ modulo every proper ideal and are not commutators}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
L.~N.~Vaserstein asked whether there are an integer $n>2$ and a ring $A$ with $1$ such that the group $\E_n(A)$ generated by the elementary matrices contains a matrix that is nonscalar modulo every proper ideal and is not a commutator. This is Problem 16.23 of the Kourovka Notebook. The answer is yes, for every $n\ge3$ and $A=\CC[t]$. The main input is a theorem of R.~K.~Dennis and L.~N.~Vaserstein from 1988: the commutator width of $\SL_n(\CC[t])$ is infinite. If one starts from a matrix that is not a product of three commutators, it is enough to add multiples of the first row to the other rows. We also give a proof that does not use their theorem. It follows W.~van der Kallen's proof from 1982 that $\SL_n(\CC[t])$ does not have bounded word length with respect to elementary matrices, with differential forms in place of algebraic $K$-theory. It gives explicit matrices over $F[t]$ for a field $F$ that is finitely generated over $\Q$. For $n=3$ and $A=\CC[t]$ the result has been checked in Lean~4. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

For a ring $A$ with $1$ let $\E_n(A)$ be the subgroup of $\GL_n(A)$ that is generated by the elementary matrices $T_{ij}(a)=1+ae_{ij}$ with $i\ne j$ and $a\in A$. Problem 16.23 of the Kourovka Notebook~\cite{Kou}, posed by L.~N.~Vaserstein, reads as follows:
\begin{quote}
Is there, for some $n>2$ and a ring $A$ with $1$, a matrix in $E_n(A)$ that is nonscalar modulo any proper ideal and is not a commutator?
\end{quote}
A matrix $X$ is \emph{scalar} modulo an ideal $I$ if its image over $A/I$ is $\lambda\cdot1$ for some $\lambda\in A/I$. We write $[P,Q]=PQP^{-1}Q^{-1}$. The matrices below are not commutators of any two elements of $\GL_n(A)$, so it does not matter whether commutators in $\E_n(A)$, in $\SL_n(A)$ or in $\GL_n(A)$ are meant.

\begin{theorem}\label{thm:answer}
Let $n\ge3$ and $r\ge1$. There is a matrix in $\E_n(\CC[t])$ that is nonscalar modulo every proper ideal of $\CC[t]$ and is not a product of $r$ commutators of elements of $\GL_n(\CC[t])$.
\end{theorem}

The case $r=1$ answers the question. The essential part of Theorem~\ref{thm:answer} was known. Dennis and Vaserstein proved that, for a fixed $n\ge2$ and a field $F$ of infinite transcendence degree over its prime field, there is no bound for the number of commutators that are needed to express the elements of $\SL_n(F[t])$ \cite[Theorem~1]{DV88}. Their proof uses van der Kallen's theorem~\cite{vdK82} that, for the same $n$ and $F$, there is no bound for the number of elementary matrices either. In Section~\ref{sec:short} we show how Theorem~\ref{thm:answer} follows from \cite[Theorem~1]{DV88}. This takes only a few lines. The ring $\Z$ gives no example: according to a recent preprint of G.~Yehuda~\cite{Yeh26}, every element of $\SL_n(\Z)$ is a commutator if $n\ge3$.

In Section~\ref{sec:explicit} we give a second proof, which does not use these theorems and gives explicit matrices. Let $F$ be a field of characteristic $0$. For $u\in F^\times$ let
\begin{equation}\label{eq:H}
W_u=T_{12}(ut)\,T_{21}(-u^{-1}t)\,T_{12}(ut),\qquad H_u=W_uW_{-1}.
\end{equation}
These are elements of $\E_n(F[t])$.

\begin{theorem}\label{thm:explicit}
Let $n\ge3$, $r\ge1$ and $m\ge8n^2r$. Let $F$ be a field that contains $2m$ elements $x_1,y_1,\dots,x_m,y_m$ that are algebraically independent over $\Q$, and let
\begin{equation}\label{eq:X}
X=T_{31}(1)\,[H_{x_1},H_{y_1}]\,[H_{x_2},H_{y_2}]\cdots[H_{x_m},H_{y_m}]\in\E_n(F[t]).
\end{equation}
Then the entries of $X$ in the positions $(2,1)$ and $(3,1)$ generate the unit ideal of $F[t]$, and therefore $X$ is nonscalar modulo every proper ideal. Moreover, $X$ is not a product of $r$ commutators of elements of $\GL_n(F[t])$.
\end{theorem}

Since $\CC$ has infinite transcendence degree over $\Q$, this proves Theorem~\ref{thm:answer} again. We can also take the finitely generated field $F=\Q(x_1,y_1,\dots,x_m,y_m)$. For $n=3$ and $r=1$ it is enough that $m\ge37$, see Remark~\ref{rem:37}.

The plan of this proof is van der Kallen's. In~\cite{vdK82} he compares the values at $t=0$ and $t=1$ in the Steinberg group and gets, from a short product of elementary matrices over $F[t]$, a short expression for an element of $K_2(F)$. He then shows that a sum of many Steinberg symbols $\{x_i,y_i\}$ is in general not a sum of few symbols. For this he works in the Milnor ring of $F$. In twice the $(B+1)$-st power of a sum of $B+1$ symbols, all terms with a repeated symbol vanish, and what is left is $2(B+1)!$ times the product of the $B+1$ symbols; if the sum could be written with $B$ symbols, this would be zero \cite[Lemma~1.3 and Proposition~1.5]{vdK82}. I.~V.~Erovenko~\cite{Ero04} gave explicit matrices. Like the product of commutators in~\eqref{eq:X}, they have one factor for each of many pairs of algebraically independent elements. We follow the same two steps, but we replace $K_2(F)$ and the Milnor ring by the differential forms of $F$ over $\Q$, modulo exact forms. The symbol $\{x,y\}$ then becomes the form $\dlog x\wedge\dlog y$. The argument applies directly to products of commutators in $\GL_n(F[t])$, and all steps can be checked by direct computation.

\section{The answer from the theorem of Dennis and Vaserstein}\label{sec:short}

Let $A$ be a commutative ring and $n\ge2$. A column $(a_1,\dots,a_n)$ over $A$ is \emph{unimodular} if its entries generate the unit ideal. We say that $A$ satisfies $S_n$ if for every unimodular column $(a_1,\dots,a_n)$ there are $b_2,\dots,b_n\in A$ such that the column $(a_2+b_2a_1,\dots,a_n+b_na_1)$ is unimodular. (This means that the stable rank of $A$ is at most $n-1$.)

\begin{proposition}\label{prop:sr}
Let $n\ge3$ and $r\ge1$, and let $A$ be a commutative ring that satisfies $S_n$. If $\E_n(A)$ contains a matrix that is not a product of $r+2$ commutators of elements of $\GL_n(A)$, then $\E_n(A)$ contains a matrix that is nonscalar modulo every proper ideal and is not a product of $r$ commutators of elements of $\GL_n(A)$.
\end{proposition}

\begin{proof}
Let $M\in\E_n(A)$ be a matrix that is not a product of $r+2$ commutators. Its first column $(a_1,\dots,a_n)$ is unimodular, because $M$ is invertible. Choose $b_2,\dots,b_n$ as in $S_n$ and let
\[
U=\prod_{i=2}^nT_{i1}(b_i)=1+\sum_{i=2}^nb_ie_{i1},\qquad X=UM\in\E_n(A).
\]
The first column of $X$ is $(a_1,a_2+b_2a_1,\dots,a_n+b_na_1)$. If $X$ is scalar modulo an ideal $I$, then its entries in the positions $(2,1),\dots,(n,1)$ lie in $I$. They generate the unit ideal, so $I=A$. Moreover, $U$ is a product of two commutators (for general unitriangular matrices see \cite[Lemma~13]{DV88}), because
\[
T_{21}(b_2)=[T_{23}(b_2),T_{31}(1)]\qquad\text{and}\qquad1+\sum_{i=3}^nb_ie_{i1}=\Bigl[1+\sum_{i=3}^nb_ie_{i2},\,T_{21}(1)\Bigr].
\]
The inverse of a commutator is a commutator. So if $X$ were a product of $r$ commutators, then $M=U^{-1}X$ would be a product of $r+2$ commutators.
\end{proof}

For $n=3$ and $A=\CC[t]$ one can also use another result of Dennis and Vaserstein. By \cite[Lemma~9]{DV88}, every matrix in $\SL_3(A)$ is, up to a bounded number of commutators, of the form $\operatorname{diag}(B,1)$ with $B\in\SL_2(A)$. A cyclic permutation of the rows, which costs a bounded number of commutators as well, moves the first column of $B$ to the positions $(2,1)$ and $(3,1)$, and this column is unimodular.

\begin{proof}[Proof of Theorem~\ref{thm:answer}]
The ring $A=\CC[t]$ satisfies $S_n$ for $n\ge3$. To see this, let $(a_1,\dots,a_n)$ be unimodular. If $a_1=0$, we take all $b_i=0$. Otherwise there is $b_3\in\{0,1\}$ such that $a_3'=a_3+b_3a_1$ is not zero. Choose $b_2\in\CC$ different from $-a_2(z)/a_1(z)$ for each of the finitely many zeros $z$ of $a_3'$ with $a_1(z)\ne0$, and let $b_i=0$ for $i>3$. Suppose that $a_2+b_2a_1$, $a_3'$ and $a_4,\dots,a_n$ have a common zero $z$. By the choice of $b_2$ we have $a_1(z)=0$, so all $a_i$ vanish at $z$, a contradiction. So these polynomials have no common zero, and they generate the unit ideal.

Since $A$ is Euclidean, $\E_n(A)=\SL_n(A)$. By \cite[Theorem~1]{DV88} there is a matrix $M\in\SL_n(A)$ that is not a product of $r+2$ commutators of elements of $\SL_n(A)$. If $P\in\GL_n(A)$, then $\det P$ is a nonzero constant. Let $\delta\in\CC$ be an $n$-th root of it. Then $\delta^{-1}P\in\SL_n(A)$, and commutators do not change if we replace $P$ by $\delta^{-1}P$. So $M$ is not a product of $r+2$ commutators of elements of $\GL_n(A)$ either, and we can apply Proposition~\ref{prop:sr}.
\end{proof}

\section{Explicit matrices}\label{sec:explicit}

In this section $F$ is a field of characteristic $0$ and $n\ge3$.

\subsection*{A \texorpdfstring{$2$}{2}-form for matrices over \texorpdfstring{$F[t]$}{F[t]}}
Let $\Om=\bigoplus_{k\ge0}\Om^k$ be the exterior algebra over $F$ of the module $\Om^1=\Om^1_{F/\Q}$ of K\"ahler differentials, with the exterior derivative $d$. We omit the sign $\wedge$ in products. Let $\Om[t]=F[t]\otimes_F\Om$. We extend $d$ to $\Om[t]$ by letting it act on the coefficients of the powers of $t$, so $dt=0$, and write $\dd$ for the derivative with respect to $t$. Then $d$ and $\dd$ commute. The map $\int_0^1\colon\Om[t]\to\Om$ with $t^k\omega\mapsto\frac1{k+1}\omega$ and the substitutions $t=0$ and $t=1$ commute with $d$, and $\int_0^1\dd\omega=\omega(1)-\omega(0)$.

We apply $d$ and $\dd$ to matrices over $\Om[t]$ entry by entry. If $P$ and $Q$ are square matrices whose entries are homogeneous of degree $p$ and $q$, respectively, then
\begin{equation}\label{eq:rules}
d(PQ)=dP\,Q+(-1)^pP\,dQ,\qquad\tr(PQ)=(-1)^{pq}\tr(QP).
\end{equation}
For $G\in\GL_n(F[t])$ let
\[
\varphi(G)=\tr\bigl(G^{-1}\dd G\cdot G^{-1}dG\cdot G^{-1}dG\bigr)\in\Om^2[t],\qquad\Phi(G)=\int_0^1\varphi(G)\in\Om^2,
\]
and for $g,h\in\GL_n(F)$ let
\[
\beta(g,h)=\tr\bigl(g^{-1}dg\cdot dh\,h^{-1}\bigr)\in\Om^2.
\]
Up to a constant factor, $\varphi(G)$ is the part of $\tr((G^{-1}DG)^3)$ that contains $Dt$, where $D=d+Dt\,\dd$ is the full derivative. The next lemma comes from the well-known identity
\[
\tr\bigl(((GH)^{-1}D(GH))^3\bigr)=\tr\bigl((G^{-1}DG)^3\bigr)+\tr\bigl((H^{-1}DH)^3\bigr)-3D\tr\bigl(G^{-1}DG\cdot DH\,H^{-1}\bigr),
\]
which is behind the Polyakov--Wiegmann formula in physics, see \cite[equation~(7)]{GW}. We give a direct proof.

\begin{lemma}\label{lem:cocycle}
For $G,H\in\GL_n(F[t])$ there is $\kappa\in\Om^1$ such that
\[
\Phi(GH)=\Phi(G)+\Phi(H)-\beta(G(1),H(1))+\beta(G(0),H(0))+d\kappa.
\]
\end{lemma}

\begin{proof}
Let
\[
A=G^{-1}dG,\qquad a=G^{-1}\dd G,\qquad C=dH\,H^{-1},\qquad c=\dd H\,H^{-1}.
\]
The entries of $A$ and $C$ have degree $1$, and those of $a$ and $c$ have degree $0$. From $d(G^{-1})=-G^{-1}dG\,G^{-1}$ and the corresponding formulas for $\dd$ and $H$ we get
\begin{equation}\label{eq:MC}
dA=-A^2,\qquad dC=C^2,\qquad\dd A=da+Aa-aA,\qquad\dd C=dc+cC-Cc.
\end{equation}
For the third one, $\dd A=-aA+G^{-1}d(Ga)=-aA+Aa+da$, and the last one follows in the same way from $\dd C=d(cH)H^{-1}-Cc$. We have $(GH)^{-1}d(GH)=H^{-1}(A+C)H$ and $(GH)^{-1}\dd(GH)=H^{-1}(a+c)H$. Therefore
\begin{equation}\label{eq:lhs}
\varphi(GH)=\tr\bigl((a+c)(A+C)^2\bigr),\qquad\varphi(G)=\tr(aA^2),\qquad\varphi(H)=\tr(cC^2).
\end{equation}
We claim that
\begin{equation}\label{eq:key}
\varphi(GH)=\varphi(G)+\varphi(H)-\dd\tr(AC)+d\bigl(\tr(aC)-\tr(Ac)\bigr).
\end{equation}
By \eqref{eq:rules} and \eqref{eq:MC},
\begin{align*}
\dd\tr(AC)&=\tr\bigl((da+Aa-aA)C\bigr)+\tr\bigl(A(dc+cC-Cc)\bigr),\\
d\tr(aC)&=\tr(da\,C)+\tr(aC^2),\\
d\tr(Ac)&=-\tr(A^2c)-\tr(A\,dc).
\end{align*}
So the last two terms of \eqref{eq:key} add up to
\[
-\tr(AaC)+\tr(aAC)-\tr(AcC)+\tr(ACc)+\tr(aC^2)+\tr(A^2c).
\]
By the second rule in \eqref{eq:rules}, $\tr(AaC)=-\tr(aCA)$, $\tr(AcC)=-\tr(cCA)$, $\tr(ACc)=\tr(cAC)$ and $\tr(A^2c)=\tr(cA^2)$. So the sum is
\[
\tr\bigl(a(AC+CA+C^2)\bigr)+\tr\bigl(c(A^2+AC+CA)\bigr),
\]
and by \eqref{eq:lhs} this is $\varphi(GH)-\varphi(G)-\varphi(H)$. This proves \eqref{eq:key}. Now we integrate from $0$ to $1$. Since $A$ and $C$ at $t=s$ are $G(s)^{-1}dG(s)$ and $dH(s)\,H(s)^{-1}$ for $s\in\{0,1\}$, the lemma follows with $\kappa=\int_0^1(\tr(aC)-\tr(Ac))$.
\end{proof}

We write $\omega\equiv\omega'$ if $\omega-\omega'\in d\Om^1$. For $G,H\in\GL_n(F[t])$ let
\[
B(G,H)=\beta(G(1),H(1))-\beta(G(0),H(0)).
\]
So $\Phi(GH)\equiv\Phi(G)+\Phi(H)-B(G,H)$. The trace of a product of two matrices with entries in $\Om^1$ is a sum of $n^2$ products of two elements of $\Om^1$. Hence $B(G,H)$ is a sum of $2n^2$ such products.

\begin{lemma}\label{lem:comm}
If $c=[P,Q]$ with $P,Q\in\GL_n(F[t])$, then
\[
\Phi(c)\equiv B(Q,P)-B(P,Q)+B(c,QP).
\]
If $X\in\GL_n(F[t])$ is a product of $r\ge1$ commutators, then $\Phi(X)\equiv\rho$, where $\rho$ is a sum of at most $8n^2r-2n^2$ products of two elements of $\Om^1$.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:cocycle} to both sides of $c\cdot QP=PQ$ and to $QP$ and get
\[
\Phi(c)+\Phi(Q)+\Phi(P)-B(Q,P)-B(c,QP)\equiv\Phi(P)+\Phi(Q)-B(P,Q).
\]
This is the first statement. So the second one holds for $r=1$. If $X=c_1\cdots c_r$ with commutators $c_i$, then
\[
\Phi(X)\equiv\sum_{i=1}^r\Phi(c_i)-\sum_{i=1}^{r-1}B(c_1\cdots c_i,c_{i+1}),
\]
and we need at most $6n^2r+2n^2(r-1)$ products.
\end{proof}

\subsection*{The value for \texorpdfstring{$X$}{X}}
For $u\in F^\times$ let $\dlog u=u^{-1}du\in\Om^1$.

\begin{lemma}\label{lem:value}
Let $x_1,y_1,\dots,x_m,y_m\in F^\times$, and let $X$ be as in \eqref{eq:X}. Then
\[
\Phi(X)\equiv-4\sum_{i=1}^m\dlog x_i\dlog y_i.
\]
\end{lemma}

\begin{proof}
The matrix $W_u$ in \eqref{eq:H} is $1$ for $t=0$, and for $t=1$ it is
\[
\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
\]
in the first two rows and columns and the identity in the others. So $H_u(0)=1$ and $H_u(1)=D_u$, where $D_u=\diag(u,u^{-1},1,\dots,1)$. Let $c_i=[H_{x_i},H_{y_i}]$. Then $c_i(0)=c_i(1)=1$, because diagonal matrices commute. We have $\beta(1,h)=\beta(h,1)=0$ for all $h$, and
\[
\beta(D_u,D_v)=\dlog u\dlog v+(-\dlog u)(-\dlog v)=2\dlog u\dlog v .
\]
By Lemma~\ref{lem:comm},
\[
\Phi(c_i)\equiv\beta(D_{y_i},D_{x_i})-\beta(D_{x_i},D_{y_i})=2\dlog y_i\dlog x_i-2\dlog x_i\dlog y_i=-4\dlog x_i\dlog y_i.
\]
Let $T=T_{31}(1)$. Then $dT=0$, so $\Phi(T)=0$ and $B(T,H)=0$ for all $H$. Since $c_i(0)=c_i(1)=1$, all other terms $B$ that occur when we apply Lemma~\ref{lem:cocycle} to the product $Tc_1\cdots c_m$ are also zero. So $\Phi(X)\equiv\sum_i\Phi(c_i)$.
\end{proof}

\subsection*{A form that is not exact}

\begin{lemma}\label{lem:log}
Let $z_1,\dots,z_N\in F$ be algebraically independent over $\Q$, where $N\ge1$. Then $\dlog z_1\dlog z_2\cdots\dlog z_N\notin d\Om^{N-1}$.
\end{lemma}

\begin{proof}
Suppose that $\dlog z_1\cdots\dlog z_N=d\eta$ with $\eta\in\Om^{N-1}$. There is a subfield $L$ of $F$ that is finitely generated over $\Q$ and contains $z_1,\dots,z_N$ and all elements of $F$ that occur in an expression for $\eta$. In characteristic $0$ the natural map $F\otimes_L\Om^1_{L/\Q}\to\Om^1_{F/\Q}$ is injective, so $\Om_{L/\Q}\to\Om$ is injective too, and the equation holds in $\Om^N_{L/\Q}$ with $\eta\in\Om^{N-1}_{L/\Q}$. We extend $z_1,\dots,z_N$ to a transcendence basis $z_1,\dots,z_M$ of $L$ over $\Q$ and let $K=\Q(z_1,\dots,z_M)$. Then $L$ is a finite extension of $K$, and $\dlog z_1,\dots,\dlog z_M$ is a basis of the $L$-vector space $\Om^1_{L/\Q}$. Let $\theta_1,\dots,\theta_M$ be the derivations of $L$ with
\[
df=\sum_{i=1}^M\theta_i(f)\dlog z_i\qquad(f\in L).
\]
So $\theta_i(z_j)$ is $z_i$ for $j=i$ and $0$ for $j\ne i$. We write $\eta$ in terms of the products of the $\dlog z_i$, which are closed forms, and compare the coefficients of $\dlog z_1\cdots\dlog z_N$ in $d\eta$. This gives
\begin{equation}\label{eq:one}
1=\sum_{i=1}^N(-1)^{i-1}\theta_i(f_i),
\end{equation}
where $f_i\in L$ is the coefficient in $\eta$ of the product of all $\dlog z_j$ with $j\le N$ and $j\ne i$.

The derivation $\theta_i$ maps $K$ to $K$. It has a unique extension to a derivation of a finite Galois extension of $K$ that contains $L$, so this extension commutes with the Galois group. Therefore $\Tr_{L/K}(\theta_i(f))=\theta_i(\Tr_{L/K}(f))$ for $f\in L$. We apply the trace to \eqref{eq:one} and see that $[L:K]$ is a sum of elements $\pm\theta_i(g_i)$ with $g_i\in K$. Now we embed $K$ in the field $\Q((z_1))((z_2))\cdots((z_M))$ of iterated Laurent series. Its elements are formal series $\sum c_\gamma z^\gamma$ with $c_\gamma\in\Q$ and $\gamma\in\Z^M$. The map $\sum c_\gamma z^\gamma\mapsto\sum\gamma_ic_\gamma z^\gamma$ is a derivation of this field. It agrees with $\theta_i$ on $K$, because it does so on $z_1,\dots,z_M$. So the series of $\theta_i(g_i)$ has constant coefficient $0$ for all $i$. This is a contradiction, because $[L:K]\ne0$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:explicit}}
Let $c_i=[H_{x_i},H_{y_i}]$ and $M=c_1\cdots c_m$. All factors in \eqref{eq:H} are $1$ outside the first two rows and columns and have determinant $1$. So $M$ has the entries
\[
\begin{pmatrix}p&q\\v&w\end{pmatrix},\qquad pw-qv=1,
\]
in the first two rows and columns and agrees with the identity elsewhere. We obtain $X=T_{31}(1)M$ from $M$ by adding the first row to the third row. So the first column of $X$ is $(p,v,p,0,\dots,0)$. Since $pw-qv=1$, the entries $X_{21}=v$ and $X_{31}=p$ generate the unit ideal. If $X$ is scalar modulo an ideal $I$, then $v$ and $p$ lie in $I$, and therefore $I=F[t]$.

Suppose that $X$ is a product of $r$ commutators of elements of $\GL_n(F[t])$. Let
\[
\omega=\sum_{i=1}^m\dlog x_i\dlog y_i\in\Om^2.
\]
By Lemmas~\ref{lem:comm} and~\ref{lem:value} there are $\rho\in\Om^2$ and $\kappa\in\Om^1$ such that
\begin{equation}\label{eq:rho}
\omega=\rho+d\kappa
\end{equation}
and $\rho$ is a sum of $k$ products of two elements of $\Om^1$ for some $k\le8n^2r-2n^2<m$. The factor $-\frac14$ is included in $\rho$ and $\kappa$. The forms $\omega$ and $d\kappa$ are closed, so $\rho$ is closed. Elements of even degree commute with all elements of $\Om$. Therefore
\[
\omega^m-\rho^m=(\omega-\rho)\sum_{j=0}^{m-1}\omega^j\rho^{m-1-j}=d\Bigl(\kappa\sum_{j=0}^{m-1}\omega^j\rho^{m-1-j}\Bigr).
\]
A product of two elements of $\Om^1$ has square $0$. In the expansion of $\rho^m$ every term contains one of the $k$ products at least twice, because $k<m$. So $\rho^m=0$. In the same way we get
\[
\omega^m=m!\,\dlog x_1\dlog y_1\dlog x_2\dlog y_2\cdots\dlog x_m\dlog y_m.
\]
So the form $\dlog x_1\dlog y_1\cdots\dlog x_m\dlog y_m$ is exact. This contradicts Lemma~\ref{lem:log}. \qed

\begin{remark}\label{rem:37}
Let $r=1$ and $X=[P,Q]$. The matrices $X(0)$ and $X(1)$ are both equal to $T_{31}(1)$, so $B(X,QP)=0$, and Lemma~\ref{lem:comm} gives $\Phi(X)\equiv B(Q,P)-B(P,Q)$. Hence we can take $k\le4n^2$ in the proof, and $X$ is not a commutator if $m\ge4n^2+1$ and $x_1,y_1,\dots,x_m,y_m$ are algebraically independent over $\Q$. For $n=3$ this is $m\ge37$.
\end{remark}

\begin{remark}
The proof also shows that $c_1\cdots c_m\in\E_n(F[t])$ is not a product of $r$ commutators of elements of $\GL_n(F[t])$ if $m\ge8n^2r$ and $x_1,y_1,\dots,x_m,y_m$ are algebraically independent over $\Q$. The factor $T_{31}(1)$ is only needed for the condition on ideals, and without it the argument works for $n=2$ as well. For fields of characteristic $0$ this gives another proof of \cite[Theorem~1]{DV88}.
\end{remark}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The answer to Problem 16.23 has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement says that for every integer $r\ge0$ there is a matrix $X\in\GL_3(\CC[t])$ with the following properties. It lies in the subgroup generated by the matrices $T_{ij}(a)$ with $i\ne j$ and $a\in\CC[t]$. The entries $X_{21}$ and $X_{31}$ generate the unit ideal. For every proper ideal $I$ of $\CC[t]$, the image of $X$ over $\CC[t]/I$ is not a scalar matrix. Finally, $X$ is not a product of at most $r$ commutators of elements of $\GL_3(\CC[t])$. There are no hypotheses, and the proof uses no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. For $n=3$ this contains Theorem~\ref{thm:answer}.

The formal proof follows Section~\ref{sec:explicit} for $n=3$ and $F=\CC$, with a slightly different count and $m=108r+1$. It uses finitely many commuting derivations in place of K\"ahler differentials, and Hahn series in place of iterated Laurent series. The explicit formula for the matrix is not part of the formal statement. Theorems~\ref{thm:answer} and~\ref{thm:explicit} for other $n$ and $F$, Proposition~\ref{prop:sr} and Remark~\ref{rem:37} have not been formalized. The files are available at \url{https://coldharvest.io/run/81}.

\subsection*{Use of AI}
The mathematics in this paper that goes beyond the cited sources was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.5 (Anthropic) wrote an outline of a possible positive answer for a ring of continuous functions, which depended on an unproved step. The proofs given here do not use it.
\item GPT-6.3 Astra (OpenAI), given that outline, noticed that the theorem of Dennis and Vaserstein leads to a positive answer, and wrote a proof for $n=3$ and $A=\CC[t]$ in run 81 of ColdHarvest, a public record of AI attempts on open problems. Claude Mythos 5.2 (Anthropic) reviewed the proof in the same run. The outline and the proof are on the page of that run.
\item GPT-6.3 Astra wrote a first Lean proof, which assumed the theorem of Dennis and Vaserstein. Claude Fable 5.2 (Anthropic) reviewed its statement.
\item For a proof without this assumption, Claude Opus 5.6 (Anthropic) proposed to follow van der Kallen's plan with a $2$-form that is an integral over $t$. Claude Opus 5.5 worked this out for commutators, with explicit matrices, and wrote the Lean proof. GPT-6.3 Astra compared the resulting formal statement with the problem.
\item Claude Opus 5.6 wrote the proofs given here from these sources, for all $n\ge3$ and more general rings and fields, and drafted the text of this paper. GPT-6.3 Astra checked the draft.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The infinite commutator width of $\SL_n(\CC[t])$ is due to Dennis and Vaserstein~\cite{DV88}. The two main steps of the proof in Section~\ref{sec:explicit}, the comparison of the values at $t=0$ and $t=1$ and the use of a power of a sum of symbols, are due to van der Kallen~\cite{vdK82}. We have not found the version with differential forms in the literature, but we would not be surprised if it is known to experts. For $n=3$ this result of Dennis and Vaserstein is also stated in the survey \cite[Theorem~3.9]{HSVZ}. The preprint~\cite{DJMM} of 2026, which solves eight other problems of the Kourovka Notebook with an AI system, does not treat Problem 16.23. The edition of the Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.


\begin{thebibliography}{9}

\bibitem{DV88} R. K. Dennis and L. N. Vaserstein, \emph{On a question of M.~Newman on the number of commutators}, J. Algebra \textbf{118} (1988), no.~1, 150--161. \href{https://doi.org/10.1016/0021-8693(88)90055-5}{doi:10.1016/0021-8693(88)90055-5}.

\bibitem{DJMM} W. van Doorn, E. Judin, P. Monticone and D. Morrison, \emph{On some problems from the Kourovka Notebook}, preprint, 2026, \href{https://arxiv.org/abs/2607.17477}{arXiv:2607.17477}.

\bibitem{Ero04} I. V. Erovenko, \emph{$\mathrm{SL}_n(F[x])$ is not boundedly generated by elementary matrices: explicit proof}, Electron. J. Linear Algebra \textbf{11} (2004), 162--167. \href{https://doi.org/10.13001/1081-3810.1129}{doi:10.13001/1081-3810.1129}.

\bibitem{GW} K. Gaw\k{e}dzki and K. Waldorf, \emph{Polyakov--Wiegmann formula and multiplicative gerbes}, J. High Energy Phys. \textbf{2009}, no.~9, 073. We cite the preprint \href{https://arxiv.org/abs/0908.1130}{arXiv:0908.1130}.

\bibitem{HSVZ} R. Hazrat, A. Stepanov, N. Vavilov and Z. Zhang, \emph{Commutator width in Chevalley groups}, Note Mat. \textbf{33} (2013), no.~1, 139--170. We cite the preprint \href{https://arxiv.org/abs/1206.2128}{arXiv:1206.2128}.

\bibitem{vdK82} W. van der Kallen, \emph{$\mathrm{SL}_3(\mathbb C[X])$ does not have bounded word length}, in: Algebraic $K$-Theory, Part~I (Oberwolfach, 1980), Lecture Notes in Math. \textbf{966}, Springer, Berlin, 1982, pp.~357--361. \href{https://doi.org/10.1007/BFb0062183}{doi:10.1007/BFb0062183}.

\bibitem{Kou} E. I. Khukhro and V. D. Mazurov (eds.), \emph{Unsolved Problems in Group Theory. The Kourovka Notebook}, No.~21, \href{https://arxiv.org/abs/1401.0300v52}{arXiv:1401.0300v52}, December 14, 2026.

\bibitem{Yeh26} G. Yehuda, \emph{Every element of $\mathrm{SL}_n(\mathbb Z)$ is a commutator for $n\ge3$}, preprint, 2026, \href{https://arxiv.org/abs/2612.30757}{arXiv:2612.30757}.

\end{thebibliography}
\end{document}